%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Refutation of Dvořáková–Velká Conjecture 9 on Generalized Pseudostandard Fixed Points},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 68R15, 05A05},
  pdfkeywords={generalized pseudostandard words, primitive morphisms, antimorphisms, palindromic closure, combinatorics on words, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Refutation of Dvo\v{r}\'akov\'a--Velk\'a Conjecture 9...]{Refutation of Dvo\v{r}\'akov\'a--Velk\'a Conjecture 9 on Generalized Pseudostandard Fixed Points}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 19, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/arxiv-1701-04472-fixed-points-morphisms}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Conjecture~9 of Dvořáková and Velká (\texttt{ar\penalty5000{}Xiv:1701.\allowbreak{}04472v1}, page~6; Conjecture~1, \emph{Integers} 18 (2018), \#A21) asserts that every aperiodic, non-standard-Sturmian binary generalized pseudostandard fixed point of a primitive morphism is fixed by some $\varphi_k$ ($k \ge 1$). Here $\varphi_k \colon 0 \mapsto 0(110)^k$, $1 \mapsto 1(001)^k$; we refute this conjecture with the $14$-uniform primitive morphism $H = \varphi_2 \circ \mu$ defined by $H(0) = 01101101001001$ and $H(1) = 10010010110110$. Its fixed point $u = H^\omega(0)$ is aperiodic (via $u(14n) = u(n)$ and $u(14n+7) = \overline{u(n)}$), begins with $011$ (excluding standard Sturmian words), and disagrees with $\varphi_k(u)$ at index $5$ ($k=1$), index $35$ ($k=2$), and index $8$ ($k \ge 3$). Because $H$ intertwines the reversal and exchange antimorphisms and transports every bounded palindromic closure step $x \mapsto y = (x1)^t$ with $|y| \le 2|x|$, $u$ is generated as a binary generalized pseudostandard word by $(01^\omega, E(RREREERE)^\omega)$. Pure-kernel Lean~4 proves all $12$ results unconditionally ($3$ theorems, $3$ propositions, $5$ lemmas, $1$ corollary). Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1701-04472-fixed-points-morphisms}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Generalized pseudostandard words were introduced by de~Luca and De~Luca~\cite{deluca2006pseudopalindrome} as a natural extension of standard episturmian words~\cite{droubay2001episturmian}, replacing iterated ordinary palindromic closure with closures taken with respect to multiple involutory antimorphisms. Over the binary alphabet $\Sigma = \{0,1\}$, there are exactly two involutory antimorphisms: the reversal map $R$ and the exchange (complement-reversal) map $E$. Their combinatorics, normalization, periodicity, and factor complexity have been studied extensively~\cite{blondinmasse2013generalized,jajcayova2014palindromic,florian2016periodicity,florian2017complexity,florian2019normalization}.

A central structural problem in this theory is to classify which binary generalized pseudostandard words arise as fixed points of primitive morphisms. In~\cite{velka2018fixed}, Dvořáková and Velká proved that for every integer $k \ge 1$, the $(3k+1)$-uniform primitive morphism
\[
  \varphi_k \colon 0 \longmapsto 0(110)^k, \qquad 1 \longmapsto 1(001)^k,
\]
fixes the aperiodic, non-standard-Sturmian binary generalized pseudostandard word $u(01^\omega, R(ER^k)^\omega)$. Based on this family and an investigation of morphic closure rules, they formulated the following conjecture (Conjecture~9 of \href{https://arxiv.org/abs/1701.04472v1}{\nolinkurl{arXiv:1701.04472v1}}, p.~6; identically Conjecture~1 of \emph{Integers}~18 (2018), \#A21, p.~9), which was subsequently mentioned in~\cite{florian2019normalization} and motivated a related question on morphisms in classes $A_1$ and $A_2$ in~\cite[arXiv version, p.~20]{ambroz2020morphisms}.

\begin{quote}
  \noindent\textbf{Conjecture~9 (Dvořáková and Velká~\cite{velka2018fixed}).}
  \emph{Let $u \in \{0,1\}^{\mathbb{N}}$ be an aperiodic binary generalized pseudostandard word that is not standard Sturmian. If $u$ is a fixed point of a primitive morphism, then $u = \varphi_k(u)$ for some integer $k \ge 1$.}
\end{quote}

We refute Conjecture~9 directly using an explicit $14$-uniform witness. Let $\mu \colon 0 \mapsto 01,\ 1 \mapsto 10$ denote the Thue--Morse morphism, and define
\[
  H := \varphi_2 \circ \mu \colon
  \begin{cases}
    0 \longmapsto 01101101001001,\\
    1 \longmapsto 10010010110110.
  \end{cases}
\]
Because $H(0)$ starts with $0$ and has length $14 \ge 2$, iterating $H$ on $0$ defines a unique infinite fixed point $u = H^\omega(0)$ beginning with $0$ (its complement $H^\omega(1)$ begins with $1$). The algebraic key is that composing $\varphi_2$ with $\mu$ turns the $R$-palindromes $\varphi_2(0), \varphi_2(1)$ into $E$-palindromes $H(0), H(1)$ that intertwine $R$ and $E$:
\[
  R(H(w)) = H(E(w)), \quad E(H(w)) = H(R(w)) \quad (w \in \Sigma^*).
\]
This intertwining allows $H$ to transport any bounded palindromic closure step (after appending $1$, with $|y| \le 2|x|$) while swapping $R$ and $E$, generating a $4$-step scaled closure chain $x_{n+4} = H(x_n)$ ($n \ge 1$) along the periodic period-$8$ antimorphism directive sequence $\Theta = E(RREREERE)^\omega = (ERREREER)^\omega$ (developed in Section~\ref{sec:transport} and Table~\ref{tab:chain}).

\begin{highlightbox}
\begin{theorem}[Refutation of Conjecture~9]\label{thm:refutation}
  Conjecture~9 is false: the fixed point $u = H^\omega(0)$ of the $14$-uniform primitive morphism $H = \varphi_2 \circ \mu$ is an aperiodic binary generalized pseudostandard word that is not standard Sturmian and is not a fixed point of $\varphi_k$ for any integer $k \ge 1$.
\end{theorem}
\end{highlightbox}

All $12$ numbered results in this manuscript (Lemmas~\ref{lem:primitive}--\ref{lem:column}, \ref{lem:not-sturmian}, \ref{lem:intertwining}; Propositions~\ref{prop:aperiodic}, \ref{prop:excludes-phi}, \ref{prop:chain-step}; Theorems~\ref{thm:refutation}, \ref{thm:transport}, \ref{thm:generated-by}; and Corollary~\ref{cor:pseudostandard}) are formalized unconditionally in pure-kernel Lean~4 (\texttt{Arxiv1701\_\allowbreak{}04472}, $12$ of $12$ compared theorems, zero \texttt{sorry} outside \texttt{Challenge.lean}, zero \texttt{native\_\allowbreak{}decide}, and standard axioms only).

The argument proceeds in four steps. First, Section~\ref{sec:prelim} establishes that $H$ is primitive, constructs its fixed point $u = H^\omega(0)$, and records the column identities $u(14n) = u(n)$ and $u(14n+7) = \overline{u(n)}$. Second, Section~\ref{sec:aperiodic} proves that $u$ is aperiodic, is not standard Sturmian, and is fixed by no $\varphi_k$ ($k \ge 1$). Third, Section~\ref{sec:transport} proves the intertwining symmetry of $H$ and the bounded closure transport theorem, showing that $(01^\omega, E(RREREERE)^\omega)$ generates $u$ and completing Theorem~\ref{thm:refutation}. Fourth, Section~\ref{sec:diagnostic} summarizes the independent diagnostic script and contextual remarks, Section~\ref{sec:trust-boundary} presents the formal verification boundary, and Section~\ref{sec:data} collects prior-work search scope, directions for further work, data availability, and AI disclosure.

\section{Preliminaries and the Witness Morphism}\label{sec:prelim}

Write $\Sigma = \{0,1\}$, with bit complement $\bar{0} = 1$ and $\bar{1} = 0$, extended letterwise to finite words $\Sigma^*$. Infinite words are functions $u \colon \mathbb{N} \to \Sigma$ indexed from $0$, with length-$n$ prefix $\operatorname{pre}(u,n) = u_0 u_1 \cdots u_{n-1}$. A finite word $w \in \Sigma^*$ is a \emph{prefix} of $u$ if $w = \operatorname{pre}(u,|w|)$.

\begin{definition}[Antimorphisms and generalized pseudostandard words]
  Define the two involutory antimorphisms $R, E \colon \Sigma^* \to \Sigma^*$ by
  \[
    R(a_1 \cdots a_m) = a_m \cdots a_1, \qquad E(a_1 \cdots a_m) = \bar{a}_m \cdots \bar{a}_1,
  \]
  and let $\bar{R} = E$ and $\bar{E} = R$. For $t \in \{R, E\}$, a word $p \in \Sigma^*$ is a \emph{$t$-palindrome} if $t(p) = p$. The \emph{$t$-palindromic closure} of $w \in \Sigma^*$, denoted $w^t$, is the shortest $t$-palindrome having $w$ as a prefix.

  An infinite word $u \in \Sigma^{\mathbb{N}}$ is \emph{generated by a directive bi-sequence} $(\Delta, \Theta) \in \Sigma^{\mathbb{N}} \times \{R,E\}^{\mathbb{N}}$ if the sequence of finite words $w_0 = \varepsilon$, $w_{n+1} = (w_n \Delta_n)^{\Theta_n}$ ($n \ge 0$) consists entirely of prefixes of $u$. Such a word is called a \emph{binary generalized pseudostandard word}. It is \emph{standard Sturmian} if it is aperiodic and generated by $(\Delta, R^\omega)$ for some $\Delta \in \Sigma^{\mathbb{N}}$.
\end{definition}

Note that $|w_{n+1}| \ge |w_n| + 1$ for every $n \ge 0$, so $|w_n| \ge n$ and the prefix chain $(w_n)_{n \ge 0}$ determines $u$ uniquely. In the Lean formalization (\texttt{Challenge.lean}), $0$-indexed $(\Delta_n, \Theta_n)$ corresponds to the $1$-indexed $(\delta_{n+1}, \vartheta_{n+1})$ of~\cite{velka2018fixed}.

\begin{definition}[Morphisms, primitivity, and aperiodicity]
  A morphism $f \colon \Sigma^* \to \Sigma^*$ is determined by the images $f(0), f(1) \in \Sigma^*$. It is \emph{primitive} if there exists $n \ge 1$ such that both $0$ and $1$ occur in $f^n(0)$ and in $f^n(1)$. An infinite word $u$ is a \emph{fixed point} of $f$ if $f(\operatorname{pre}(u,n))$ is a prefix of $u$ for every $n \ge 0$ and $\sup_n |f(\operatorname{pre}(u,n))| = \infty$. Finally, $u$ is \emph{eventually periodic} if there exist $N \ge 0$ and $p \ge 1$ such that $u(n+p) = u(n)$ for all $n \ge N$, and \emph{aperiodic} otherwise.
\end{definition}

For our witness morphism $H = \varphi_2 \circ \mu$, we have $H(0) = 01101101001001$ and $H(1) = 10010010110110$, both of length $14$. Writing $n = \sum_{j=0}^{r-1} d_j 14^j$ in base $14$, define $u \colon \mathbb{N} \to \Sigma$ by folding the base-$14$ digits from most significant to least significant starting from $0$: $u(0) = 0$ and $u(14q + r) = H(u(q))_r$ for $q \ge 0$ and $0 \le r < 14$.

\begin{lemma}[Primitivity of $H$]\label{lem:primitive}
  The morphism $H$ is primitive.
\end{lemma}
\begin{proof}
  Direct inspection of the length-$14$ images $H(0)$ and $H(1)$ shows that each contains both $0$ and $1$, so $n = 1$ witnesses primitivity directly.
\end{proof}

\begin{lemma}[Fixed point property]\label{lem:fixed}
  The infinite word $u = H^\omega(0)$ is a fixed point of $H$.
\end{lemma}
\begin{proof}
  Because $H$ is $14$-uniform and $H(0)_0 = 0$, the base-$14$ digit recurrence satisfies $u(14q + r) = H(u(q))_r$ for every $q \ge 0$ and $0 \le r < 14$. Hence for every $n \ge 0$, the word $H(\operatorname{pre}(u,n))$ has length $14n$ and agrees letter-by-letter with $\operatorname{pre}(u,14n)$. Since $14n \to \infty$, $u$ is a fixed point of $H$.
\end{proof}

\begin{lemma}[Column self-similarity]\label{lem:column}
  For every $n \ge 0$,
  \[
    u(14n) = u(n) \qquad \text{and} \qquad u(14n + 7) = \overline{u(n)}.
  \]
\end{lemma}
\begin{proof}
  By direct inspection, $H(0)_0 = 0$, $H(1)_0 = 1$, $H(0)_7 = 1$, and $H(1)_7 = 0$. Substituting $r = 0$ and $r = 7$ into $u(14n + r) = H(u(n))_r$ yields both identities immediately.
\end{proof}

\section{Aperiodicity, Exclusion of Standard Sturmian Words, and the \texorpdfstring{$\varphi_k$}{phi\_k} Family}\label{sec:aperiodic}

The two column identities of Lemma~\ref{lem:column} yield a short, self-contained strong-induction proof that $u$ is aperiodic, without invoking general Cobham-type theorems.

\begin{proposition}[Aperiodicity]\label{prop:aperiodic}
  The infinite word $u = H^\omega(0)$ is aperiodic.
\end{proposition}
\begin{proof}
  Suppose for contradiction that $u$ is eventually periodic, and choose the least positive eventual period $p \ge 1$ together with $N \ge 0$ such that $u(n+p) = u(n)$ for all $n \ge N$. By induction, $u(n + 7p) = u(n)$ for every $n \ge N$.
  \begin{itemize}
    \item \emph{Case 1: $p$ is even.} Write $p = 2m$ with $1 \le m < p$, so $7p = 14m$. For every $n \ge N$, we have $14n \ge N$, and Lemma~\ref{lem:column} gives
    \[
      \begin{aligned}
        u(n + m) &= u(14n + 14m) = u(14n + 7p) \\
                 &= u(14n) = u(n).
      \end{aligned}
    \]
    Hence $m$ is a strictly smaller positive eventual period, contradicting the minimality of $p$.
    \item \emph{Case 2: $p$ is odd.} Write $p = 2r + 1$ with $r \ge 0$, so $7p = 14r + 7$. For every $n \ge N$, $14n \ge N$, and Lemma~\ref{lem:column} yields
    \[
      \begin{aligned}
        u(n) &= u(14n) = u(14n + 7p) \\
             &= u(14(n+r) + 7) = \overline{u(n+r)}.
      \end{aligned}
    \]
    If $r = 0$ (i.e., $p = 1$), this reads $u(N) = \overline{u(N)}$, which is impossible. If $r \ge 1$, then applying $u(m+r) = \overline{u(m)}$ twice gives $u(n + 2r) = \overline{u(n+r)} = u(n)$ for all $n \ge N$; since $1 \le 2r = p - 1 < p$, this again contradicts the minimality of $p$.
  \end{itemize}
  Thus no positive eventual period exists.
\end{proof}

\begin{lemma}[Not standard Sturmian]\label{lem:not-sturmian}
  The infinite word $u = H^\omega(0)$ is not standard Sturmian.
\end{lemma}
\begin{proof}
  Suppose $u$ is generated by $(\Delta', R^\omega)$ with prefix chain $w'_0 = \varepsilon$ and $w'_{n+1} = (w'_n \Delta'_n)^R$. Because $u$ begins with $H(0) = 01101101001001$, its first three letters are $011$. Step~$0$ forces $w'_1 = (\Delta'_0)^R = \Delta'_0 = 0$. Step~$1$ gives $w'_2 = (0 \Delta'_1)^R$: if $\Delta'_1 = 0$, then $w'_2 = 00$, contradicting $u_1 = 1$; if $\Delta'_1 = 1$, then $w'_2 = (01)^R = 010$, contradicting $u_2 = 1$. Hence no directive sequence $(\Delta', R^\omega)$ generates $u$.
\end{proof}

\begin{proposition}[Exclusion of the family $\{\varphi_k\}_{k \ge 1}$]\label{prop:excludes-phi}
  For no integer $k \ge 1$ is $u = H^\omega(0)$ a fixed point of $\varphi_k$.
\end{proposition}
\begin{proof}
  Recall that $\varphi_k$ is $(3k+1)$-uniform with $\varphi_k(0) = 0(110)^k$ and $\varphi_k(1) = 1(001)^k$. From $H(0) = 01101101001001$ and $H(1) = 10010010110110$, we read off $u_0 = 0$, $u_1 = 1$, $u_2 = 1$, $u_{\val{mismatch_idx_phi1}} = 1$, $u_{\val{mismatch_idx_phik}} = 0$, and at index $\val{mismatch_idx_phi2} = 2 \cdot 14 + 7$, Lemma~\ref{lem:column} gives $u_{\val{mismatch_idx_phi2}} = \overline{u_2} = 0$. Suppose $\varphi_k(u) = u$ for some $k \ge 1$:
  \begin{itemize}
    \item \emph{$k = 1$:} Because $\varphi_1(0)\varphi_1(1) = 0110\,1001$ is a prefix of $\varphi_1(u)$, we have $\varphi_1(u)_{\val{mismatch_idx_phi1}} = 0 \ne 1 = u_{\val{mismatch_idx_phi1}}$.
    \item \emph{$k = 2$:} Since $|\varphi_2(a)| = 7$ and $\val{mismatch_idx_phi2} = \val{mismatch_idx_phi1} \cdot 7 + 0$, we obtain $\varphi_2(u)_{\val{mismatch_idx_phi2}} = \varphi_2(u_{\val{mismatch_idx_phi1}})_0 = \varphi_2(1)_0 = 1 \ne 0 = u_{\val{mismatch_idx_phi2}}$.
    \item \emph{$k \ge 3$:} Since $|\varphi_k(0)| = 3k + 1 \ge 10$, index $\val{mismatch_idx_phik}$ lies inside $\varphi_k(u_0) = 0(110)^k$; writing $\val{mismatch_idx_phik} = 1 + 2 \cdot 3 + 1$ gives $\varphi_k(u)_{\val{mismatch_idx_phik}} = 1 \ne 0 = u_{\val{mismatch_idx_phik}}$.
  \end{itemize}
  All three cases contradict $\varphi_k(u) = u$ (Figure~\ref{fig:transport}B).
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.92\linewidth]{figures/closure_transport_and_mismatches.png}
  \caption{Analytical mechanisms of Theorem~\ref{thm:transport} and Proposition~\ref{prop:excludes-phi}. (A)~Exhaustive $8$-letter window match length across all $16$ letter tuples for each block offset $k \in \{0,\dots,13\}$: every unaligned offset $k \ne 6$ matches at most $6$ initial letters (failing by the seventh letter), leaving only the half-shift $k = 6$ (forcing $a = e = \bar{t}(1)$, then ruled out by propagating to $b = t(1)$) and the aligned boundary $k = 13$ (pulling back via $H$). (B)~Exact length-$42$ prefix comparison of $u = H^\omega(0)$ against $\varphi_1(u)$, the representative $\varphi_3(u)$, and $\varphi_2(u)$, highlighting mismatch indices $\val{mismatch_idx_phi1}$, $\val{mismatch_idx_phik}$, and $\val{mismatch_idx_phi2}$ (every $\varphi_k(u)$ with $k \ge 3$ shares $0(110)^3$ and likewise disagrees at index $\val{mismatch_idx_phik}$).}
  \label{fig:transport}
\end{figure}

\section{Bounded Closure Transport and Pseudostandard Generation}\label{sec:transport}

It remains to show that $u = H^\omega(0)$ is a binary generalized pseudostandard word. The proof rests on the intertwining symmetry of $H$ and a bounded closure transport theorem.

\begin{lemma}[Intertwining symmetry]\label{lem:intertwining}
  For every antimorphism $t \in \{E, R\}$ and every finite binary word $s \in \Sigma^*$,
  \[
    \bar{t}(H(s)) = H(t(s)).
  \]
\end{lemma}
\begin{proof}
  For a single letter, direct inspection gives $E(H(0)) = H(0)$, $E(H(1)) = H(1)$, $R(H(0)) = H(1)$, and $R(H(1)) = H(0)$, which says precisely $\bar{t}(H(a)) = H(t(a))$ for all $a \in \Sigma$ and $t \in \{E, R\}$. Inducting on $|s|$ using the morphism property $H(aw) = H(a)H(w)$ and the antimorphism property $\tau(uv) = \tau(v)\tau(u)$ yields
  \[
    \begin{aligned}
      \bar{t}(H(aw)) &= \bar{t}(H(w))\,\bar{t}(H(a)) \\
                     &= H(t(w))\,H(t(a)) = H(t(aw)).
    \end{aligned}\qedhere
  \]
\end{proof}

A short overlap observation drives the minimality step below: if $uv$ is a $\tau$-palindrome ($\tau \in \{E,R\}$) with $|v| \le |u|$, then writing $u = ps$ with $|p| = |v|$ forces $\tau(v)\tau(s)\tau(p) = psv$, hence $\tau(v) = p$ and $\tau(s) = s$; that is, $\operatorname{drop}(|v|, u)$ is a $\tau$-palindrome. Conversely, if $\operatorname{drop}(j, w)$ is a $\tau$-palindrome ($j \le |w|$), then $w \cdot \tau(\operatorname{take}(j,w))$ is a $\tau$-palindrome of length $|w| + j$.

\begin{theorem}[Bounded closure transport]\label{thm:transport}
  Let $x, y \in \Sigma^*$ satisfy $|y| \le 2|x|$ and $y = (x1)^t$ for some $t \in \{E, R\}$. Then $|H(y)| \le 2|H(x)|$ and $H(y) = (H(x)1)^{t'}$ for some $t' \in \{E, R\}$.
\end{theorem}
\begin{proof}
  We establish the sharper indexed claim with $t' = \bar{t}$ (which is proved by the internal lemma \texttt{arch\_\allowbreak{}transport\_\allowbreak{}at} in Lean; the compared theorem \texttt{arch\_\allowbreak{}transport} packages the result existentially via \texttt{ArchStep}, while Proposition~\ref{prop:chain-step} records the exact flipped index directly). The length bound $|H(y)| = 14|y| \le 2 \cdot 14|x| = 2|H(x)|$ is immediate from $14$-uniformity. Write $y = x1z$; then $|y| \le 2|x|$ implies $|z| < |x|$ (in particular $x$ is nonempty). Since $y$ is a $t$-palindrome, Lemma~\ref{lem:intertwining} shows $H(y)$ is a $\bar{t}$-palindrome; since $H(1)$ begins with $1$, $H(y) = H(x)H(1)H(z)$ has $H(x)1$ as a prefix.

  First, applying the overlap observation to $y = (x1)z$ with $|z| < |x| < |x1|$ shows that the suffix $\operatorname{drop}(|z|, x1) = b v 1$ is a $t$-palindrome, where $b = x_{|z|}$ is the $|z|$-th letter of $x$. Endpoint symmetry of $t$-palindromes therefore forces
  \begin{equation}\label{eq:forced-b}
    b = t(1).
  \end{equation}

  Suppose for contradiction that a shorter $\bar{t}$-palindrome $q = H(x)1w$ extends $H(x)1$ with $|q| < |H(y)|$, so $|w| < 14|z| + 13$. Write $|w| = 14j + k$ with $0 \le k \le 13$; then $j \le |z| < |x|$, so we may write $\operatorname{drop}(j,x) = a s$ ($a \in \Sigma$, $s \in \Sigma^*$). Because $|w| < 14|x| + 1 = |H(x)1|$, the overlap observation implies that
  \[
    \begin{aligned}
      P &:= \operatorname{drop}(14j + k,\, H(x)1) \\
        &\phantom{:}= \operatorname{drop}(k, H(a))\, H(s)\, 1
    \end{aligned}
  \]
  is a $\bar{t}$-palindrome. We analyze the residue $k$ in two cases (Figure~\ref{fig:transport}A).

  \emph{Case 1: Aligned ($k = 13$).} Here $14j + 13 = |w| < 14|z| + 13$ forces $j < |z|$ strictly. Since $H(0)$ ends in $1$ and $H(1)$ ends in $0$, $\operatorname{drop}(13, H(a)) = \bar{a}$, so $P = \bar{a}\,H(s)\,1$ is a $\bar{t}$-palindrome. Endpoint symmetry forces $\bar{a} = \bar{t}(1)$ (hence $a = t(1)$) and $\bar{t}(H(s)) = H(s)$. By Lemma~\ref{lem:intertwining} and injectivity of $H$, $t(s) = s$, so $as1 = \operatorname{drop}(j, x1)$ is a $t$-palindrome. Extending $x1$ on the right by $t(\operatorname{take}(j, x1))$ produces a $t$-palindrome of length $|x1| + j < |x1| + |z| = |y|$, contradicting $y = (x1)^t$.

  \emph{Case 2: Unaligned ($0 \le k \le 12$).} Since $j \le |z|$, the letter $b = x_{|z|}$ occurs in $as = \operatorname{drop}(j,x)$. We show that every letter occurring in $as$ equals $\bar{t}(1)$:
  \begin{itemize}
    \item If $s = \varepsilon$, exhaustive verification over all $\val{short_table_cases}$ triples $(t, k, a) \in \{E,R\} \times \{0,\dots,12\} \times \Sigma$ shows that $\operatorname{drop}(k, H(a))\,1$ is a $\bar{t}$-palindrome in only $\val{short_table_hits}$ cases, all satisfying $a = \bar{t}(1)$.
    \item If $s$ is nonempty, write $s = s_0 s'$ and $t(s) = c v$. Applying $\bar{t}$ to $P$ and using Lemma~\ref{lem:intertwining} gives
    \[
      \begin{aligned}
        &\operatorname{drop}(k, H(a))\,H(s_0)\,H(s')\,1 \\
        &\qquad = \bar{t}(1)\,H(c)\,H(v)\,\bar{t}(\operatorname{drop}(k, H(a))).
      \end{aligned}
    \]
    Set $e := \bar{t}(1) \in \Sigma$. Comparing the first $8$ letters equates the length-$8$ prefix of $\operatorname{drop}(k, H(a))\,H(s_0)$ with that of $e\,H(c)$. Exhaustive finite checking over all $\val{offset_table_cases}$ tuples $(k, a, s_0, c, e)$ with $0 \le k \le 12$ yields only $\val{offset_table_hits}$ matches, all at the half-block shift $k = 6$ with $a = e = \bar{t}(1)$ (Figure~\ref{fig:transport}A). Substituting $k = 6$ gives $\operatorname{drop}(6, H(a)) = a\,\varphi_2(\bar{a})$, so stripping the outer letters $a$ and $1$ from $P$ leaves the half-block shift identity
    \[
      \varphi_2(\bar{a})\,H(s) = H(t(s))\,\bar{t}(\varphi_2(\bar{a})).
    \]
    More generally, we prove by induction on $m = |u'| = |v'|$ that whenever equal-length words $u', v' \in \Sigma^*$ satisfy $\varphi_2(\bar{a})\,H(u') = H(v')\,\bar{t}(\varphi_2(\bar{a}))$, every letter of $u'$ equals $a$. The base case $m = 0$ is vacuous. For $m \ge 1$, write $u' = b_1 u''$ and $v' = c_1 v''$. Because $H(d) = \varphi_2(d)\,\varphi_2(\bar{d})$ and $\varphi_2(0) \ne \varphi_2(1)$, comparing the first length-$7$ $\varphi_2$-blocks forces $c_1 = \bar{a}$, and comparing the second length-$7$ blocks forces $b_1 = \bar{c}_1 = a$. Cancelling both matched blocks restores $\varphi_2(\bar{a})\,H(u'') = H(v'')\,\bar{t}(\varphi_2(\bar{a}))$ on length $m - 1$, completing the induction. Applying this invariant to $u' = s$ and $v' = t(s)$ forces every letter of $s$ to equal $a = \bar{t}(1)$.
  \end{itemize}
  In both subcases, $b \in as$ implies $b = \bar{t}(1) = \overline{t(1)}$, contradicting~\eqref{eq:forced-b}. Hence every $\bar{t}$-palindrome extending $H(x)1$ has length at least $|H(y)|$, so $H(y) = (H(x)1)^{\bar{t}}$; taking $t' = \bar{t}$ completes the proof.
\end{proof}

Now define the directive bi-sequence $(\Delta, \Theta)$ with $\Delta = 01^\omega$ ($\Delta_0 = 0$, $\Delta_{n+1} = 1$) and $\Theta = E(RREREERE)^\omega = (ERREREER)^\omega$, so that $\Theta_{n+4} = \overline{\Theta_n}$ for all $n \ge 0$. Define the closure chain $(\tilde{x}_i)_{i \ge 0}$ (corresponding to $x_{i+1} = \tilde{x}_i$ in Table~\ref{tab:chain} and \texttt{archChain i} in Lean) by
\[
  \begin{aligned}
    \tilde{x}_0 &= 01, & \tilde{x}_1 &= 0110, \\
    \tilde{x}_2 &= \varphi_2(0), & \tilde{x}_3 &= H(0),
  \end{aligned}
\]
and recursively $\tilde{x}_{i+4} = H(\tilde{x}_i)$ for all $i \ge 0$.

\begin{table}[t]\papertablefit{1}
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \caption{Exact closure prefix chain $x_n = \tilde{x}_{n-1}$ ($1 \le n \le 8$) under $(\Delta, \Theta) = (01^\omega, (ERREREER)^\omega)$, computed hermetically by \texttt{compute.py}.}
  \label{tab:chain}
  \begin{tabular}{@{}cccccc@{}}
    \toprule
    $n$ & $\Delta_{n-1}$ & $\Theta_{n-1}$ & Word $x_n$ & $|x_n|$ & $|x_n|/|x_{n-1}|$ \\
    \midrule
    \valtable{closure_chain_rows}
    \bottomrule
  \end{tabular}
\end{table}

\begin{proposition}[Closure prefix chain]\label{prop:chain-step}
  For every $i \ge 0$, $|\tilde{x}_{i+1}| \le 2|\tilde{x}_i|$ and $\tilde{x}_{i+1} = (\tilde{x}_i 1)^{\Theta_{i+1}}$.
\end{proposition}
\begin{proof}
  For the four base indices $i = 0, 1, 2, 3$, direct closure computation gives:
  \[
    \begin{aligned}
      \tilde{x}_1 &= (011)^R = 0110, & |\tilde{x}_1| &= \val{x2_len} \le 2 \cdot \val{x1_len}, \\
      \tilde{x}_2 &= (01101)^R = 0110110, & |\tilde{x}_2| &= \val{x3_len} \le 2 \cdot \val{x2_len}, \\
      \tilde{x}_3 &= (01101101)^E = H(0), & |\tilde{x}_3| &= \val{x4_len} \le 2 \cdot \val{x3_len}, \\
      \tilde{x}_4 &= (H(0)1)^R = H(\tilde{x}_0), & |\tilde{x}_4| &= \val{x5_len} \le 2 \cdot \val{x4_len}.
    \end{aligned}
  \]
  For $i \ge 4$, write $i = j + 4$ and assume the claim holds at $j$: $|\tilde{x}_{j+1}| \le 2|\tilde{x}_j|$ and $\tilde{x}_{j+1} = (\tilde{x}_j 1)^{\Theta_{j+1}}$. Since $\Theta_{j+5} = \overline{\Theta_{j+1}}$, the proof of Theorem~\ref{thm:transport} (with $t = \Theta_{j+1}$ and $t' = \bar{t}$) yields $|\tilde{x}_{j+5}| = |H(\tilde{x}_{j+1})| \le 2|H(\tilde{x}_j)| = 2|\tilde{x}_{j+4}|$ and $\tilde{x}_{j+5} = H(\tilde{x}_{j+1}) = (H(\tilde{x}_j)1)^{\overline{\Theta_{j+1}}} = (\tilde{x}_{j+4}1)^{\Theta_{j+5}}$.
\end{proof}

\begin{theorem}[Explicit generation]\label{thm:generated-by}
  The infinite word $u = H^\omega(0)$ is generated by the directive bi-sequence $(\Delta, \Theta) = (01^\omega, E(RREREERE)^\omega)$.
\end{theorem}
\begin{proof}
  Set $w_0 = \varepsilon$ and $w_{n+1} = \tilde{x}_n$ for $n \ge 0$. Clearly $w_1 = \tilde{x}_0 = 01 = (\varepsilon \cdot 0)^E = (w_0 \Delta_0)^{\Theta_0}$, and Proposition~\ref{prop:chain-step} gives $w_{n+2} = (w_{n+1} \Delta_{n+1})^{\Theta_{n+1}}$ for every $n \ge 0$. Moreover, $w_4 = \tilde{x}_3 = H(0)$ is a prefix of $u$, and by induction using Lemma~\ref{lem:fixed}, $w_{4m+4} = H^{m+1}(0)$ is a prefix of $u$ for every $m \ge 0$. Since each $w_n$ is a prefix of $w_{n+1}$, every $w_n$ is a prefix of $u$.
\end{proof}

\begin{corollary}[Generalized pseudostandardness]\label{cor:pseudostandard}
  The infinite word $u = H^\omega(0)$ is a binary generalized pseudostandard word.
\end{corollary}
\begin{proof}
  Immediate from Theorem~\ref{thm:generated-by} by taking $(\Delta, \Theta) = (01^\omega, E(RREREERE)^\omega)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:refutation}]
  Combining Lemma~\ref{lem:primitive}, Lemma~\ref{lem:fixed}, Proposition~\ref{prop:aperiodic}, Lemma~\ref{lem:not-sturmian}, Proposition~\ref{prop:excludes-phi}, and Corollary~\ref{cor:pseudostandard} exhibits an aperiodic, non-standard-Sturmian binary generalized pseudostandard word $u = H^\omega(0)$ fixed by the primitive morphism $H$ yet not fixed by $\varphi_k$ for any integer $k \ge 1$, refuting Conjecture~9.
\end{proof}

\section{Diagnostic Computation and Structural Remarks}\label{sec:diagnostic}

Although all $12$ numbered results above are proved unconditionally in pure-kernel Lean~4 without external computational axioms, we include an independent hermetic exact integer/string diagnostic script (\texttt{compute.py}) as an expository check. It verifies the intertwining laws on all $\val{intertwining_words}$ binary words of length at most $8$, generates the exact closure chain through $x_8$ ($|x_6| = \val{x6_len}$, $|x_7| = \val{x7_len}$, $|x_8| = \val{x8_len}$; Table~\ref{tab:chain}) and $x_9$ ($|x_9| = \val{x9_len}$), verifies the $\val{short_table_cases}$ triples of the short-word check ($\val{short_table_hits}$ hits) and $\val{offset_table_cases}$ tuples of the $8$-letter window check ($\val{offset_table_hits}$ hits at $k=6$), and checks the $\varphi_k$ mismatch index $\val{mismatch_idx_phik}$ explicitly for $3 \le k \le \val{k_checked_max}$.

\begin{table}[t]\papertablefit{2}
  \centering
  \scriptsize
  \setlength{\tabcolsep}{2.8pt}
  \caption{Finite diagnostic exploration of $H_k = \varphi_k \circ \mu$ ($1 \le k \le \val{family_k_max}$). Only $k = 2$ is formalized unconditionally in Lean~4; $k \ge 3$ records finite prefix checks only.}
  \label{tab:family}
  \begin{tabular}{@{}cccclc@{}}
    \toprule
    $k$ & $|H_k(0)|$ & Shift & $\Theta_k$ & \begin{tabular}[b]{@{}c@{}}Mismatch\\vs.\ $\varphi_k$\end{tabular} & Verification \\
    \midrule
    \valtable{family_exploration_rows}
    \bottomrule
  \end{tabular}
\end{table}

\medskip
\noindent\textbf{Remark 1 (Normalization and class $A_1 \cap P$).}
The following observations lie outside the Lean formalization and are recorded strictly as literature context. Applying the normalization rules of Blondin Massé, Paquin, Tremblay, and Vuillon~\cite[Theorem~27]{blondinmasse2013generalized} to $(01^\omega, (ERREREER)^\omega)$ rewrites the initial pair $(0, E)$ to $(01, RE)$ via rule~(ii) ($i = 1$), while rule~(iv) never fires because every length-$3$ factor of $01^\omega$ ends in $11$ (never $b\bar{b}$), producing the normalized directive bi-sequence $(01^\omega, R(ERREREER)^\omega)$ (verified through $x_9$ in \texttt{compute.py}), directly paralleling Dvořáková and Velká's $(01^\omega, R(ER^k)^\omega)$. Moreover, applying Lemma~\ref{lem:intertwining} twice gives $R(H^2(a)) = H^2(R(a)) = H^2(a)$ ($a \in \Sigma$) and $E(H^2(0)) = H(R(H(0))) = H^2(1)$. In Definitions~6 and~9 of Ambrož, Masáková, and Pelantová~\cite{ambroz2020morphisms}, taking the empty common palindrome prefix $p = \varepsilon$ places $H^2$ in class $P$, and taking the empty antipalindromic suffix places $H^2$ in class $A_1$. Hence $H^2 \in A_1 \cap P$ fixes $u = H^\omega(0) = (H^2)^\omega(0)$, providing an example for Open Problem~(i) of~\cite[arXiv version, p.~20]{ambroz2020morphisms} (while the broader classification of classes $A_1$ and $A_2$ remains distinct).

\medskip
\noindent\textbf{Remark 2 (Diagnostic exploration of $H_k = \varphi_k \circ \mu$).}
Table~\ref{tab:family} reports a finite computational exploration in \texttt{compute.py} of the sibling family $H_k = \varphi_k \circ \mu$ for $1 \le k \le \val{family_k_max}$. At $k = 1$, $H_1 = \varphi_1 \circ \mu = \mu^3$ generates the Thue--Morse word, which is already fixed by $\varphi_1$. For $k \in \{3, 4, \val{family_k_max}\}$, finite prefix checks exhibit an analogous $(k+2)$-step closure recurrence along $(01^\omega, (E R^k E R E^k R)^\omega)$ and a mismatch against $\varphi_k$ at index $15k + 5$; proving the infinite recurrence for general $k \ge 3$ is not formalized in Lean~4 here and is noted only as a finite diagnostic observation.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Arxiv1701\_\allowbreak{}04472} ($12$ audited declarations in the sealed snapshot) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $11$ of $11$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $12$ of $12$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 12/12 exact (automated check only). Witness module (Sanity.lean via Arxiv1701\_04472/receipt.json): 2 of 2 binder-inhabitation checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($22$ definitions ($12$ core + $10$ supporting), $12$ theorem signatures), $2$ of $2$ binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1701-04472-fixed-points-morphisms}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}22-\allowbreak{}000084}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:refutation}: Refutation of Conjecture~9 & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}not\_\allowbreak{}conjecture\_\allowbreak{}9} \\
Lemma~\ref{lem:primitive}: Primitivity of $H$ & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}arch\_\allowbreak{}primitive} \\
Lemma~\ref{lem:fixed}: Fixed point property & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}arch\_\allowbreak{}fixed} \\
Lemma~\ref{lem:column}: Column self-similarity & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}arch\_\allowbreak{}column} \\
Proposition~\ref{prop:aperiodic}: Aperiodicity & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}arch\_\allowbreak{}aperiodic} \\
Lemma~\ref{lem:not-sturmian}: Not standard Sturmian & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}arch\_\allowbreak{}not\_\allowbreak{}sturmian} \\
Proposition~\ref{prop:excludes-phi}: Exclusion of the family $\{\varphi_k\}_{k \ge 1}$ & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}arch\_\allowbreak{}excludes\_\allowbreak{}phi} \\
Lemma~\ref{lem:intertwining}: Intertwining symmetry & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}im\_\allowbreak{}anti} \\
Theorem~\ref{thm:transport}: Bounded closure transport & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}arch\_\allowbreak{}transport} \\
Proposition~\ref{prop:chain-step}: Closure prefix chain & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}arch\_\allowbreak{}chain\_\allowbreak{}step} \\
Theorem~\ref{thm:generated-by}: Explicit generation & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}arch\_\allowbreak{}is\allowbreak{}Generated\allowbreak{}By} \\
Corollary~\ref{cor:pseudostandard}: Generalized pseudostandardness & Lean Kernel & \texttt{Arxiv1701\_\allowbreak{}04472.\allowbreak{}arch\_\allowbreak{}is\allowbreak{}Generalized\allowbreak{}Pseudostandard} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work, Open Directions, Data Availability, and Use of AI}\label{sec:data}

\noindent\textbf{Prior-work search scope.}
No earlier refutation of Conjecture~9 was found in the searches logged in the companion archive (covering arXiv, Google Scholar, CORE, Semantic Scholar, zbMATH Open metadata queries, Hexagon, OEIS, DataCite/Zenodo, and public GitHub repositories; zbMATH Open citation lookups were unavailable, while forward citer~\cite{florian2019normalization} mentions the conjecture and~\cite{ambroz2020morphisms} notes it as open alongside its related question on classes $A_1$ and $A_2$). OpenAlex was temporarily unavailable because of rate limits during the logged queries, OSF Preprints was not queried because of automated-access restrictions, and unpublished institutional Czech university theses not indexed in those public databases were not inspected in full text.

\medskip
\noindent\textbf{Directions for further work.}
To the extent of our logged searches, two broader classification problems remain open: (1)~characterize all primitive binary morphisms (in particular within classes $A_1$, $A_2$, $P$, and $E\text{-}P$ of~\cite{ambroz2020morphisms}) whose fixed points are binary generalized pseudostandard words; and (2)~classify fixed points of primitive morphisms among generalized pseudostandard words over larger alphabets~\cite[Section~4]{velka2018fixed}.

\medskip
\noindent\textbf{Data availability.}
All $12$ numbered results of this manuscript are verified unconditionally by the Lean~4.35 kernel in \texttt{Arxiv1701\_\allowbreak{}04472} ($12$ of $12$ compared theorems in \texttt{comparator.json}, $44$ definition tests covering all $22$ specification definitions in \texttt{Sanity.lean}, zero \texttt{sorry} in \texttt{Solution.lean} and the proved library, zero \texttt{native\_\allowbreak{}decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, and \texttt{Quot.sound}). Mechanical Palomar Comparator verification runs after submission to Palomar; local kernel checking and statement-fidelity auditing are recorded in the companion archive (\url{https://mathdiscoveries.org/results/arxiv-1701-04472-fixed-points-morphisms}).

\medskip
\noindent\textbf{Use of AI.}
This finding, its Lean~4 formalization, its diagnostic computations, and this manuscript were generated and checked by AI systems operating under human problem selection and curation. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{family_k_max}{5}{%
  \ifstrequal{#1}{intertwining_words}{511}{%
  \ifstrequal{#1}{k_checked_max}{24}{%
  \ifstrequal{#1}{mismatch_idx_phi1}{5}{%
  \ifstrequal{#1}{mismatch_idx_phi2}{35}{%
  \ifstrequal{#1}{mismatch_idx_phik}{8}{%
  \ifstrequal{#1}{offset_table_cases}{208}{%
  \ifstrequal{#1}{offset_table_hits}{4}{%
  \ifstrequal{#1}{short_table_cases}{52}{%
  \ifstrequal{#1}{short_table_hits}{4}{%
  \ifstrequal{#1}{x1_len}{2}{%
  \ifstrequal{#1}{x2_len}{4}{%
  \ifstrequal{#1}{x3_len}{7}{%
  \ifstrequal{#1}{x4_len}{14}{%
  \ifstrequal{#1}{x5_len}{28}{%
  \ifstrequal{#1}{x6_len}{56}{%
  \ifstrequal{#1}{x7_len}{98}{%
  \ifstrequal{#1}{x8_len}{196}{%
  \ifstrequal{#1}{x9_len}{392}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{family_k_max}{five}{%
  \ifstrequal{#1}{intertwining_words}{five hundred eleven}{%
  \ifstrequal{#1}{k_checked_max}{twenty-four}{%
  \ifstrequal{#1}{mismatch_idx_phi1}{five}{%
  \ifstrequal{#1}{mismatch_idx_phi2}{thirty-five}{%
  \ifstrequal{#1}{mismatch_idx_phik}{eight}{%
  \ifstrequal{#1}{offset_table_cases}{two hundred eight}{%
  \ifstrequal{#1}{offset_table_hits}{four}{%
  \ifstrequal{#1}{short_table_cases}{fifty-two}{%
  \ifstrequal{#1}{short_table_hits}{four}{%
  \ifstrequal{#1}{x1_len}{two}{%
  \ifstrequal{#1}{x2_len}{four}{%
  \ifstrequal{#1}{x3_len}{seven}{%
  \ifstrequal{#1}{x4_len}{fourteen}{%
  \ifstrequal{#1}{x5_len}{twenty-eight}{%
  \ifstrequal{#1}{x6_len}{fifty-six}{%
  \ifstrequal{#1}{x7_len}{ninety-eight}{%
  \ifstrequal{#1}{x8_len}{one hundred ninety-six}{%
  \ifstrequal{#1}{x9_len}{three hundred ninety-two}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{closure_chain_rows}{%
1 & $0$ & $E$ & $01$ & 2 & --- \\
2 & $1$ & $R$ & $0110$ & 4 & $4/2 \le 2$ \\
3 & $1$ & $R$ & $\varphi_2(0)$ & 7 & $7/4 \le 2$ \\
4 & $1$ & $E$ & $H(0)$ & 14 & $14/7 \le 2$ \\
5 & $1$ & $R$ & $H(x_1)$ & 28 & $28/14 \le 2$ \\
6 & $1$ & $E$ & $H(x_2)$ & 56 & $56/28 \le 2$ \\
7 & $1$ & $E$ & $H(x_3)$ & 98 & $98/56 \le 2$ \\
8 & $1$ & $R$ & $H^2(0)$ & 196 & $196/98 \le 2$ \\
  }{%
  \ifstrequal{#1}{family_exploration_rows}{%
1 & 8 & 3 & $(ERERER)^\omega$ & none ($\mu^3$) & Fixed by $\varphi_1$ \\
2 & 14 & 4 & $(ERREREER)^\omega$ & index 35 & Lean-proved ($k=2$) \\
3 & 20 & 5 & $(ERRREREEER)^\omega$ & index 50 & Finite check only \\
4 & 26 & 6 & $(ERRRREREEEER)^\omega$ & index 65 & Finite check only \\
5 & 32 & 7 & $(ERRRRREREEEEER)^\omega$ & index 80 & Finite check only \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}%
}